\documentclass[11pt]{amsart}
\usepackage[a4paper,margin=2.7cm]{geometry}
\usepackage{amssymb}
\usepackage{tikz}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}{Remark}

\title[The Frobenius number of Dao's cyclic semigroups]{The Frobenius number of Dao's cyclic semigroups}
\author{Vamshi Jandhyala}
\date{Preprint, version 2, 18 November 2026 (version 1: 23 October 2026). Not peer reviewed.}

\begin{document}

\begin{abstract}
For positive integers $a_1,\dots,a_n$ ($n\ge2$, indices read cyclically) put $x_i=1+a_i+a_ia_{i+1}+\dots+a_ia_{i+1}\cdots a_{i+n-2}$. In 2018 Hailong Dao asked whether the numerical semigroup $\langle x_1,\dots,x_n\rangle$, when its generators are coprime and minimal, has Frobenius number $(n-1)(a_1a_2\cdots a_n-1)$, a direct extension of the two-generator formula. We prove this for every coprime list. The case $n=3$ is due to Herzog, Hibi and Stamate. The proof does not use the determinantal presentation of the semigroup ring; in the other direction, combined with a theorem of Goto, Kien, Matsuoka and Truong it gives, for $n\ge3$ and minimal generators, that the defining ideal is generated by the $2\times2$ minors of a $2\times n$ matrix of cyclic monomial shape and that the pseudo-Frobenius numbers are $N,2N,\dots,(n-1)N$. The argument is elementary: one identity, $a_{i-1}x_i=x_{i-1}+N$ with $N=a_1\cdots a_n-1$, turns every representation into a mixed-radix numeral modulo $N$, and carrying digits describes each residue class of the semigroup exactly.
\end{abstract}

\maketitle

\noindent\emph{Status of this preprint.} Version 2, 18 November 2026: corrections after an independent review by Codex (OpenAI). Theorem~\ref{thm:main} is unchanged from version 1 of 23 October 2026; Corollary~\ref{cor:pf} is new, replacing a remark that left the pseudo-Frobenius numbers and the presentation open. Not peer reviewed.

\section{Introduction}

Two coprime integers $u,v\ge2$ generate a numerical semigroup whose largest missing integer is $uv-u-v$. Write $u=a+1$ and $v=b+1$ and the formula becomes $ab-1$: the Frobenius number is one less than the product of the shifts. Dao~\cite{MO} asked on MathOverflow in 2018 whether this pattern survives with more generators, for a particular cyclic choice of generators that arose in his work on monomial curves~\cite{MO2}. The question had no answer for eight years. This note answers it.

\emph{A first case.} Take $(a_1,a_2,a_3)=(1,2,3)$. The recipe below gives the generators
\[
x_1=1+1+1\cdot2=4,\qquad x_2=1+2+2\cdot3=9,\qquad x_3=1+3+3\cdot1=7 .
\]
The integers not in $\langle4,7,9\rangle$ are $1,2,3,5,6,10$, so the Frobenius number is $10$. Dao's formula predicts $(n-1)(a_1a_2a_3-1)=2\cdot5=10$.

In general, fix $n\ge2$ and positive integers $a_1,\dots,a_n$, and read every index modulo $n$. Put
\[
x_i=1+\sum_{j=0}^{n-2}a_ia_{i+1}\cdots a_{i+j}\qquad(1\le i\le n),
\]
so $x_i$ is $1$ plus the $n-1$ products of consecutive $a$'s that start at $a_i$ and stop short of a full turn. Write $S=\langle x_1,\dots,x_n\rangle$ for the set of all sums $\sum\lambda_ix_i$ with $\lambda_i\in\mathbb Z_{\ge0}$, and
\[
P=a_1a_2\cdots a_n,\qquad N=P-1 .
\]
When $n=2$ the generators are $1+a_1$ and $1+a_2$, and $N=a_1a_2-1$ is the classical answer.

\begin{theorem}\label{thm:main}
If $\gcd(x_1,\dots,x_n)=1$, then $(n-1)N\notin S$ and every integer $m>(n-1)N$ lies in $S$. So the Frobenius number of $S$ is
\[
F(S)=(n-1)(a_1a_2\cdots a_n-1).
\]
\end{theorem}

Dao also assumed that the $x_i$ generate $S$ minimally. The proof does not need this. In every coprime case we computed (Remark~\ref{rem:minimal}) the generators were minimal anyway, so we do not claim the omission as a strengthening.

\subsection*{Prior work}
The family is the cyclic case of a class studied in commutative algebra. Identity~\eqref{eq:carry} below says that the monomials $X_{i-1}$ and $X_i^{a_{i-1}}$ differ in degree by the same amount $N$ for every $i$, so the $2\times2$ minors of
\[
M=\begin{pmatrix} X_2^{a_1} & X_3^{a_2} & \cdots & X_1^{a_n}\\ X_1 & X_2 & \cdots & X_n\end{pmatrix}
\]
are homogeneous and vanish on the monomial curve $t\mapsto(t^{x_1},\dots,t^{x_n})$. Goto, Kien, Matsuoka and Truong~\cite[Theorem~1.2]{GKMT} proved, for a numerical semigroup minimally generated by $n\ge3$ elements, that three conditions are equivalent: the defining ideal is generated by the $2\times2$ minors of a $2\times n$ matrix with bottom row $X_1,\dots,X_n$ and homogeneous top row; after a permutation of the generators, it is generated by the minors of such a matrix with top row $X_2^{l_2},X_3^{l_3},\dots,X_1^{l_1}$; and some pseudo-Frobenius number $\alpha$ has $(n-1)\alpha\notin S$. When they hold, the pseudo-Frobenius numbers are $\alpha,2\alpha,\dots,(n-1)\alpha$, with $\alpha$ the common degree difference, and $S$ is almost symmetric; Kien and Matsuoka~\cite[Theorem~3]{KM} extended this to cyclic two-row matrices with arbitrary exponents in both rows, where the progression starts at a shift $h$. For Dao's semigroups $\alpha=N$, so Theorem~\ref{thm:main} would follow from a presentation by the minors of $M$; for $n\ge4$ we found no proof of that presentation in the literature (for $n=3$ see the next paragraph), and recent work on when such presentations hold~\cite{MT,K} reduces the question to numerical conditions without settling this case. For $n=3$, Herzog's theorem~\cite{He} gives a presentation by the $2\times2$ minors of some $2\times3$ matrix whenever the semigroup is not symmetric. The proof below avoids the presentation and uses only arithmetic. The equivalence then runs the other way: Corollary~\ref{cor:pf} derives a presentation of this shape, and the pseudo-Frobenius numbers, from Theorem~\ref{thm:main}.

For $n=3$ the family is not new: Herzog, Hibi and Stamate~\cite[Theorem~7.11(ii)]{HHS} list the semigroups $\langle bc+b+1,\,ca+c+1,\,ab+a+1\rangle$ among the $3$-generated ones and give $F=2abc-2$, with the determinantal presentation (crediting Rosales and Garc\'{\i}a-S\'anchez). The general case is new here. The argument below was first posted by the author as a MathOverflow answer~\cite{Ans} on 22 October 2026.

\section{The carry identity}

Multiply the sum defining $x_i$ by $a_{i-1}$. Each product $a_ia_{i+1}\cdots a_{i+j}$ becomes $a_{i-1}a_i\cdots a_{i+j}$, which is a term of $x_{i-1}$, and the last one becomes the full product $P$. The constant $1$ becomes $a_{i-1}$, also a term of $x_{i-1}$. Only the constant $1$ of $x_{i-1}$ is not produced, so
\begin{equation}\label{eq:carry}
a_{i-1}\,x_i=x_{i-1}+N\qquad(1\le i\le n).
\end{equation}
In words: $a_{i-1}$ copies of $x_i$ are worth exactly one copy of $x_{i-1}$ plus $N$. In the first case, $1\cdot9=4+5$, $2\cdot7=9+5$ and $3\cdot4=7+5$.

Summing~\eqref{eq:carry} over $i$, the $x_{i-1}$ on the right run over all generators once, giving
\begin{equation}\label{eq:sum}
\sum_{i=1}^n(a_{i-1}-1)\,x_i=nN .
\end{equation}
So the vector with $a_{i-1}-1$ copies of each $x_i$ is worth $n$ times $N$; for $(1,2,3)$ it is $0\cdot9+1\cdot7+2\cdot4=15$.

Two consequences. If $P=1$ then every $a_i=1$ and every $x_i=n\ge2$, which contradicts coprimality, so $N\ge1$. And by~\eqref{eq:carry} a common divisor of $x_n$ and $N$ divides $x_{n-1}=a_{n-1}x_n-N$, then $x_{n-2}$, and so on round to $x_1$. Hence
\begin{equation}\label{eq:coprime}
\gcd(x_n,N)=1 .
\end{equation}

\section{Digit vectors}

Read~\eqref{eq:carry} modulo $N$: it says $x_{i-1}\equiv a_{i-1}x_i$, and iterating from $x_n$,
\begin{equation}\label{eq:place}
x_i\equiv\pi_i\,x_n\pmod N,\qquad \pi_i=a_ia_{i+1}\cdots a_{n-1}\ (1\le i<n),\quad\pi_n=1 .
\end{equation}
So modulo $N$ each generator is a fixed multiple of $x_n$, and a sum $\sum d_ix_i$ is $x_n$ times the number $\sum d_i\pi_i$. That number looks like a numeral with place values $\pi_i$, and it is one when each digit stays below its radix. This motivates the following definition. Call $d=(d_1,\dots,d_n)$ a \emph{digit vector} if $0\le d_i\le a_{i-1}-1$ for each $i$, and write $w(d)=\sum d_ix_i$ for its value.

So $w(d)\equiv x_n\sum_id_i\pi_i$, and $\sum_id_i\pi_i$ is an ordinary mixed-radix numeral: its place values are $\pi_n=1,\pi_{n-1}=a_{n-1},\pi_{n-2}=a_{n-2}a_{n-1},\dots,\pi_1$, and the digit in place $\pi_i$ runs below $a_{i-1}$ (the place $\pi_1$ has radix $a_n$, and $\pi_1a_n=P$). The standard facts about such numerals give the following lemma.

\begin{lemma}\label{lem:digits}
The numbers $\sum_id_i\pi_i$, as $d$ runs over digit vectors, are exactly $0,1,\dots,N$, each once. The value $0$ comes from $d=0$ and the value $N$ from the maximal vector $d_i=a_{i-1}-1$.
\end{lemma}

\begin{proof}
There are $\prod a_{i-1}=P=N+1$ digit vectors. Every integer $0\le t\le N$ has an expansion: divide by the radix of the lowest place, keep the remainder as the lowest digit, and repeat with the quotient. Two vectors with the same numeral agree in the lowest digit (both equal the remainder), and then in every digit by induction. The maximal vector gives $\sum(a_{i-1}-1)\pi_i=P-1$ because the sum telescopes.
\end{proof}

Combining the lemma with~\eqref{eq:coprime}: multiplication by $x_n$ permutes the residues modulo $N$, so the values $w(d)$ hit every nonzero residue class modulo $N$ exactly once, and the zero class twice, at $w(0)=0$ and at $w(\max)=nN$ by~\eqref{eq:sum}. Every digit vector has $w(d)\le nN$, again by~\eqref{eq:sum}. For $(1,2,3)$ the six digit vectors have values $0,4,8,7,11,15$, with residues $0,4,3,2,1,0$ modulo $5$.

\section{Proof of Theorem~\ref{thm:main}}

The plan is to describe, for each residue $r$ modulo $N$, the set $S\cap(r+N\mathbb Z)$. For $r\ne0$ it turns out to be a ladder (the zero class is the exception: $kN\in S$ exactly when $k=0$ or $k\ge n$): a lowest rung at the digit value $w(d)$ in that class, then every rung $N$ apart above it. Moving down the ladder is carrying, moving up is uncarrying, and the Frobenius number is the highest missing rung, read off from~\eqref{eq:sum}. Figure~\ref{fig:ladders} shows the ladders for $(1,2,3)$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.62]
  \foreach \r in {0,...,4} { \node at (2*\r,-1) {\small $r=\r$}; }
  \foreach \k in {0,...,4} { \node[anchor=east] at (-0.8,\k) {\small $+\k N$}; }
  \foreach \r/\k in {0/0,0/3,0/4, 1/2,1/3,1/4, 2/1,2/2,2/3,2/4, 3/1,3/2,3/3,3/4, 4/0,4/1,4/2,4/3,4/4}
     { \fill (2*\r,\k) circle (5pt); }
  \foreach \r/\k in {0/1,0/2, 1/0,1/1, 2/0, 3/0}
     { \draw (2*\r,\k) circle (5pt); }
  \foreach \r/\k/\v in {0/0/0,0/1/5,0/2/10,0/3/15,0/4/20,1/0/1,1/1/6,1/2/11,1/3/16,1/4/21,2/0/2,2/1/7,2/2/12,2/3/17,2/4/22,3/0/3,3/1/8,3/2/13,3/3/18,3/4/23,4/0/4,4/1/9,4/2/14,4/3/19,4/4/24}
     { \node[anchor=west,font=\scriptsize] at (2*\r+0.22,\k) {\v}; }
  \foreach \r/\k in {0/0,0/3,1/2,2/1,3/1,4/0}
     { \draw[thick] (2*\r,\k) circle (8pt); }
  \node[anchor=west,font=\scriptsize,align=left] at (9.6,2.6) {open: missing\\ringed: digit value $w(d)$\\each nonzero class: $w(d)+N\mathbb Z_{\ge0}$};
\end{tikzpicture}
\caption{The residue classes modulo $N=5$ of $S=\langle4,9,7\rangle$, from $(a_1,a_2,a_3)=(1,2,3)$. Each column is a class; filled dots are elements of $S$. In each nonzero class the lowest element is the value of the unique digit vector in that class, and everything $N$ above it is in $S$. In the zero class the digit values are $0$ and $nN=15$, so $5$ and $10$ are missing and $10=(n-1)N$ is the Frobenius number.}
\label{fig:ladders}
\end{figure}

\emph{Carrying down.} Let $s=\sum\lambda_ix_i$ with $\lambda\ne0$. If some $\lambda_i\ge a_{i-1}$, replace $a_{i-1}$ copies of $x_i$ by one copy of $x_{i-1}$. By~\eqref{eq:carry} the value drops by exactly $N$, the residue modulo $N$ is unchanged, and the vector stays nonzero, since a copy of $x_{i-1}$ was added. The value cannot drop forever, so the process stops at a nonzero digit vector $d$ with
\begin{equation}\label{eq:down}
s=w(d)+kN\qquad\text{for some }k\ge0 .
\end{equation}

\emph{Carrying up.} Conversely, if $\lambda\ne0$ then some $\lambda_{i-1}\ge1$, and replacing one copy of $x_{i-1}$ by $a_{i-1}$ copies of $x_i$ raises the value by exactly $N$ and keeps the vector nonzero. Repeating, $w(d)+kN\in S$ for every nonzero digit vector $d$ and every $k\ge0$.

Together with Lemma~\ref{lem:digits} and~\eqref{eq:coprime} this gives the ladders. For a nonzero residue $r$ let $d(r)$ be the unique digit vector with $w(d(r))\equiv r$; then
\[
S\cap(r+N\mathbb Z)=\{\,w(d(r))+kN:\ k\ge0\,\}.
\]
In the zero class, a nonzero element of $S$ carries down to a nonzero digit vector with residue $0$, which must be the maximal vector, so
\begin{equation}\label{eq:zero}
S\cap N\mathbb Z=\{0\}\cup\{\,nN+kN:\ k\ge0\,\}.
\end{equation}
The first display reads: in class $r$ the members of $S$ are the digit value $w(d(r))$ and everything $N$ above it. The second reads: the multiples of $N$ in $S$ are $0$ and those from $nN$ upwards.

Now the Frobenius number. In a nonzero class the largest missing integer is $w(d(r))-N$, and $w(d(r))<nN$ because the value $nN$ belongs to the zero class; so it is at most $(n-1)N-1$. In the zero class the largest missing integer is $(n-1)N$, which is positive because $n\ge2$ and $N\ge1$. Hence $(n-1)N\notin S$ and every larger integer is in $S$. \qed

\section{Remarks and checks}

\begin{remark}\label{rem:minimal}
Dao's question assumed the $x_i$ generate $S$ minimally, and the proof above never uses it. We tested whether it can fail: in all $3{,}703$ coprime lists with $2\le n\le5$ and entries at most $8$ (for $n\le3$) or $5$ (for $n=4,5$), and $14{,}459$ random coprime lists with $n\le7$, no generator was a combination of the others. We have not proved that minimality always holds.
\end{remark}

\begin{corollary}\label{cor:pf}
Let $n\ge3$, let the $x_i$ be coprime and generate $S$ minimally. Then the pseudo-Frobenius numbers of $S$ (the integers $f\notin S$ with $f+x_i\in S$ for every $i$) are exactly $N,2N,\dots,(n-1)N$, $S$ is almost symmetric, and, after a permutation of the generators, the defining ideal of the semigroup ring $k[S]$ over any field $k$ is generated by the $2\times2$ minors of a matrix $\begin{pmatrix} X_2^{l_2}&X_3^{l_3}&\cdots&X_1^{l_1}\\ X_1&X_2&\cdots&X_n\end{pmatrix}$ with positive integers $l_i$.
\end{corollary}

\begin{proof}
By the zero-class formula~\eqref{eq:zero}, $N\notin S$, since $1<n$. By~\eqref{eq:carry}, $N+x_{i-1}=a_{i-1}x_i\in S$ for every $i$, so $N$ is a pseudo-Frobenius number. By Theorem~\ref{thm:main}, $(n-1)N\notin S$. This is condition~(3) of~\cite[Theorem~1.2]{GKMT} with $\alpha=N$, and that theorem gives the presentation, the pseudo-Frobenius set $\{\alpha,\dots,(n-1)\alpha\}$ and almost symmetry.
\end{proof}

We do not claim that the matrix is $M$ itself, with $l_{i+1}=a_i$ in the original order, although the degrees agree with~\eqref{eq:carry}. The pseudo-Frobenius set was also computed directly in $2{,}186$ random coprime cases with $n\le5$ (\texttt{verify/remarks.py}) and was $\{N,\dots,(n-1)N\}$ every time.

\emph{Verification.} The accompanying repository checks Theorem~\ref{thm:main}, the ladder description of every nonzero residue class and the zero-class formula against a brute-force computation for all $2{,}379$ coprime lists with $2\le n\le6$ and entries at most $8,8,5,4,3$ respectively. An independent program, sharing no code with the first, recomputes the same Frobenius numbers by shortest paths on residues modulo the smallest generator. Further scripts reproduce the worked example and the counts in the remarks. Theorem~\ref{thm:main} is formalised in Lean~4 with Mathlib, following the steps above: the carry identity, the existence and bounds of digit vectors and their uniqueness at the maximal value, and the carrying arguments. The uniqueness of digit vectors for every value and the exact ladder equalities for each residue class are used in the text but not formalised separately. The archive is the folder \texttt{dao-cyclic-frobenius} at tag \texttt{dao-cyclic-frobenius-v2} of \url{https://github.com/jvvk/mathematics} and, identical to it, the Zenodo record \href{https://doi.org/10.5281/zenodo.24353723}{doi:10.5281/zenodo.24353723}.

\emph{Acknowledgement.} The proof was developed with the help of Claude (Anthropic) and ChatGPT (OpenAI). Claude drafted this note and the Lean formalisation. The question is due to Hailong Dao.

\end{document}